\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{xcolor,enumitem}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black,
  pdftitle={Volume-law entanglement in translation-invariant pure states},
  pdfauthor={Hexuan Li, Zhengyi Han},
}

\setlist{nosep,leftmargin=1.7em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\mA}{\mathcal A}
\newcommand{\bbZ}{\mathbb Z}
\newcommand{\bbE}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\Sign}{\mathrm{sgn}}
\newcommand{\AD}{\operatorname{Ad}}
\newcommand{\str}[1]{\mathsf{#1}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{Volume-law entanglement in translation-invariant pure states}
\author{Hexuan Li and Zhengyi Han\\[0.5ex]
{\small Yau Mathematical Sciences Center, Tsinghua University}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We disprove the zero-entropy-density conjecture for translation-invariant pure states on one-dimensional quantum spin chains. On a spin chain with a vacancy and two colours, we define a state that retains a matrix element precisely when its two words give the same ordered string of colours after deleting all vacancies. We prove purity on the full two-sided quasi-local algebra and show that the von Neumann entropy of $n$ consecutive sites is exactly $H(\mathrm{Bin}(n,2/3))+(2n/3)\log 2$. We also exhibit an explicit projection witnessing failure of half-chain Haag duality. Recording the positions of occupied sites modulo an integer yields translation-invariant pure states realizing every entropy density in $[0,\log d)$ for each on-site dimension $d\ge2$. Finally, we show that the three-state example clusters exponentially between ordered half-chains while admitting correlations arbitrarily close to one between an interval and a surrounding region, realize it as a local limit of exact translation-invariant pure ground states of a nearest-neighbour frustration-free Hamiltonian on finite rings, and determine the exact $N^{-1/4}$ decay rate of local decomposition bias.
\end{abstract}

\section{Introduction and the state}

The zero-entropy-density conjecture asks whether every translation-invariant pure state on a two-sided one-dimensional quantum spin chain has vanishing von Neumann entropy density \cite{FHM,FZ}. Examples with arbitrarily fast sublinear entropy growth were constructed by Farkas and Zimbor\'as \cite{FZ}. More recently, Liu and van Luijk \cite[Theorem 2.2]{LvL} showed that for translation-invariant pure states, zero entropy density is equivalent to half-chain Haag duality, and pointed out gaps in earlier arguments toward the conjecture. In this paper we construct an elementary counterexample on a three-state spin chain.

Let $\mA=\bigotimes_{\bbZ}M_3$ be the two-sided quasi-local spin algebra. Write $e^I_{s,t}=|s\rangle\langle t|$ for a matrix unit on a finite interval $I$ in the computational basis of words over the alphabet $\{\str0,\str a,\str b\}$, and let $\partial s$ delete every vacancy $\str0$ from a word $s$. For instance,
\[
 \partial(\str{a00b0})=\partial(\str{0a00b})=\str{ab},
 \qquad \partial(\str{0b0a0})=\str{ba}.
\]
Define a state on finite intervals by
\begin{equation}
 \omega(e^I_{s,t})=3^{-|I|}\ind_{\partial s=\partial t}. \label{eq:state}
\end{equation}
On each interval the resulting density matrix is positive, with one constant rank-one block per colour string, and has trace one. Appending or prepending the same letter to both words preserves the equality test $\partial s=\partial t$. Thus partial traces over either end are consistent, defining a state $\omega$ on $\mA$ invariant under translation by one site.

\begin{theorem}\label{thm:main}
The state \eqref{eq:state} is pure. The von Neumann entropy of its restriction to any $n$ consecutive spins is
\begin{equation}
 S_n=H(\Bin(n,2/3))+\tfrac{2n}{3}\log 2. \label{eq:entropy}
\end{equation}
In particular, $\lim_{n\to\infty} S_n/n=(2/3)\log 2>0$.
\end{theorem}

Here and below $H$ denotes Shannon entropy with natural logarithms. Each string of $m$ colours contributes a single nonzero eigenvalue $3^{-n}\binom{n}{m}$, and there are $2^m$ such strings. Thus the spectrum is the probability distribution of the colour string obtained by deleting vacancies from a uniform independent word of length $n$. Its length is distributed as $\Bin(n,2/3)$ and, conditioned on its length, its colours are independent and uniform. By the chain rule for Shannon entropy this proves \eqref{eq:entropy}; since $0\le H(\Bin(n,2/3))\le\log(n+1)$, it follows that $\lim_{n\to\infty} S_n/n=(2/3)\log 2$.

\paragraph{Why the colours can carry entropy.}
On a finite interval the colour order is a classical label. Enlarging the interval on both sides places a fixed local observation at an increasingly uncertain position within that label. A putative decomposition of the infinite state would have to retain a bias at this uncertain position, or maintain coherence between two different edits there. We bound both possibilities uniformly over all decompositions.

\paragraph{Outline.}
Sections~\ref{sec:purity} and \ref{sec:gns} give two independent proofs of purity. Section~\ref{sec:purity} uses only finite matrices and random words, while Section~\ref{sec:gns} constructs an explicit cyclic representation and exhibits a projection directly witnessing the failure of half-chain Haag duality. Section~\ref{sec:qubit} extends the construction to achieve every entropy density in $[0,\log d)$ for every on-site dimension $d\ge2$. Section~\ref{sec:clustering} proves exponential clustering between ordered half-chains alongside correlations approaching one between an interval and a surrounding region. Section~\ref{sec:ring} exhibits a nearest-neighbour frustration-free parent Hamiltonian and two sequences of exact translation-invariant pure ground states on finite rings converging locally to \eqref{eq:state} with contrasting macroscopic entropy scaling. Section~\ref{sec:bias} establishes the sharp $N^{-1/4}$ decay rate of the local decomposition bias.

\section{Purity from finite intervals}\label{sec:purity}

Let $0\le\nu\le\omega$ be any positive functional on $\mA$, with no invariance assumption. On every finite interval $J$,
\[
 0\le [3^{|J|}\nu(e^J_{x,y})]_{x,y}
 \le [\ind_{\partial x=\partial y}]_{x,y}.
\]
The upper matrix annihilates the difference of any two coordinate vectors carrying the same colour string, and hence so does the lower matrix. Taking one representative per colour string gives a principal submatrix bounded by the identity, showing that
\begin{equation}
 3^{|J|}\nu(e^J_{x,y})=K_J(\partial x,\partial y),\qquad
 0\le K_J\le 1,\qquad \sum_v|K_J(u,v)|^2\le 1. \label{eq:kernel}
\end{equation}
The row bound is uniform in the length of $J$. The matrices $K_J$ need not be diagonal.

Fix $s,t$ on an arbitrary interval $I$, put $m=|I|$, $g=\partial s$, $h=\partial t$, and extend $I$ by $N$ sites on each side to form $J$. Tensoring $e^I_{s,t}$ with identities on $J\setminus I$ gives
\begin{equation}
 3^m\nu(e^I_{s,t})=\bbE K_J(LgR,LhR), \label{eq:extension}
\end{equation}
where $L$ and $R$ are the strings obtained by deleting vacancies in the independent uniform left and right extensions, respectively. Their lengths $A=|L|$ and $B=|R|$ are independent $\Bin(N,2/3)$ variables, and conditioned on these lengths the colours of $L$ and $R$ are independent and uniform.

\begin{lemma}\label{lem:dispersion}
For independent $\Bin(N,q)$ variables $A,B$ with $0<q<1$, put $D=A+B$ and $w_j(D)=\Pr(A=j\mid D)$. Then $\bbE\max_j w_j(D)\to0$ as $N\to\infty$.
\end{lemma}
\begin{proof}
Write $p_j=\Pr(A=j)$, extended by zero outside $\{0,\dots,N\}$. Since $\Pr(D=d)w_j(d)=p_jp_{d-j}$, log-concavity of the binomial distribution places the maximum at the most even split $j=\lfloor d/2\rfloor$. Therefore
\[
 \bbE\max_j w_j(D)=\sum_j(p_j^2+p_jp_{j+1})\le2\max_j p_j=O_q(N^{-1/2}),
\]
where the last bound follows from Stirling's formula.
\end{proof}

Set $l=|g|$. Given $D$, let $U$ be an independent uniform colour string of length $D+l$. For $0\le j\le D$ let $E_j$ denote the event that the substring in positions $j+1,\dots,j+l$ is $g$. On that event let $V_j$ replace this substring by $h$. Empty substrings are allowed (when $l=0$, $E_j$ always holds and $V_j$ inserts $h$ after position $j$). Conditioning $U$ at a specified position gives the exact identity
\begin{equation}
 \bbE[K_J(LgR,LhR)\mid D]
 =2^l\,\bbE_U\sum_{j=0}^D w_j(D)\ind_{E_j}K_J(U,V_j).
 \label{eq:condition}
\end{equation}
Each event $E_j$ has probability $2^{-l}$. In terms with false indicators the value of $V_j$ is immaterial.

\subsection{Equal colour strings}

If $g=h$, then $V_j=U$. The weight $Z=2^l\sum_j w_j\ind_{E_j}$ has conditional mean one and conditional variance at most $C_l\max_j w_j$. Indeed, two tests at distance at least $l$ use disjoint coordinates, and for $l=0$ the weight is identically one. Since $|K_J(U,U)|\le1$, Lemma~\ref{lem:dispersion} and Cauchy--Schwarz allow us to replace $Z$ by one in \eqref{eq:condition} with an error that tends to zero after averaging over $D$.

The resulting average of $K_J(U,U)$ uses a uniform colour string of length $D+l$. On the other hand, expanding $\nu(1)$ on the diagonal in $J$ gives the same average with length $D+C$, where $C\sim\Bin(m,2/3)$ is independent of $D$. These length distributions approach each other in total variation: the total variation distance between a unimodal integer law and its unit translate equals its maximal point mass, and applying this to $D\sim\Bin(2N,2/3)$ at most $m$ times yields a distance of $O_m(N^{-1/2})$. Thus $3^m\nu(e^I_{s,t})=\nu(1)$.

\subsection{Unequal colour strings}

Suppose $g\ne h$. At fixed $U$, group terms with equal $V_j$. Cauchy--Schwarz and the row bound in \eqref{eq:kernel} give
\begin{equation}
 \left|\sum_j w_j\ind_{E_j}K_J(U,V_j)\right|^2
 \le\sum_{j,k}w_jw_k\ind_{E_j}\ind_{E_k}\ind_{V_j=V_k}. \label{eq:collision}
\end{equation}
For $k>j$ with $k-j\ge l$, on $E_j\cap E_k$ write $U=P g W g Q$ with $|W|=k-j-l$. Equality of the two edited strings implies
\[
 h W g=g W h.
\]
This is impossible for distinct $g,h$ of equal length. Otherwise the shorter word $a$ must be a prefix of the longer, say $ac$ for some nonempty $c$. Cancelling the leading $a$ gives $cWa=Wac$. In particular $Wa$ is a prefix of the periodic string $ccc\cdots$, so there is at most one possible $W$ of the specified length. This includes the case of an empty shorter word. Hence
\[
 \Pr_U(E_j,E_k,V_j=V_k)\le 2^{-(k-j-l)}.
\]
Using the bound one for overlapping tests and diagonal terms, the expectation of the right side of \eqref{eq:collision} is at most $C'_l\max_j w_j$, by summing a geometric series for each $j$. By \eqref{eq:condition} and Lemma~\ref{lem:dispersion}, $3^m\nu(e^I_{s,t})=0$.

We have proved $\nu=\nu(1)\omega$ on the norm-dense union of local algebras. If $\omega=t\varphi+(1-t)\psi$ for states $\varphi,\psi$ and $0<t<1$, applying this to $\nu=t\varphi$ gives $\varphi=\omega$. This proves purity among all states and completes the proof of Theorem~\ref{thm:main}. \qed

\paragraph{Checks on the two ingredients.}
With no vacancies the cut does not disperse. With just one colour, an insertion at two different cuts always yields the same colour string; in fact, that state is a phase average of product states, obtained by giving each occupied site the same random phase. Neither degenerate case gives a pure state with positive entropy density.

\section{A direct failure of half-chain Haag duality}\label{sec:gns}

We now construct an explicit cyclic representation of \eqref{eq:state}, give an independent proof of its irreducibility, and exhibit an operator missing from one half-chain von Neumann algebra. This section does not use Theorem~\ref{thm:main} or the entropy criterion of \cite{LvL}.

\subsection{The representation}

Let $X=\{\str0,\str a,\str b\}^{\bbZ}$ with uniform product measure $\mu$. Restrict to configurations with infinitely many vacancies and infinitely many colours on each side, a conull set invariant under finite replacements. Write $x\sim_R y$ if $x$ and $y$ differ on a finite set. For $x\sim_R y$, write $x\sim_S y$ if deleting the vacancies in any interval containing the differences yields the same colour string; this condition is independent of the interval by cancellation at its ends.

For each $x$, put $\mathcal C_x=[x]_R/S$. These countable sets coincide literally for $R$-equivalent configurations. On
\[
 \mathcal H=\int_X^\oplus \ell^2(\mathcal C_x)\,d\mu(x)
\]
define
\begin{equation}
 \Omega(x)=\delta_{[x]_S},\qquad
 (\pi(e^I_{s,t})\xi)(x)=\ind_{x_I=s}\,\xi(x^{I\to t}), \label{eq:rep}
\end{equation}
where $x^{I\to t}$ replaces the substring on $I$ by $t$. Measurable fibre bases can be obtained by enumerating finite replacements and keeping the first occurrence of each $S$-class, since class comparisons of two given replacements are finite-coordinate tests.

Finite replacements preserve $\mu$ between the corresponding cylinders, so \eqref{eq:rep} respects adjoints. Multiplication and consistency follow from the matrix-unit relations, and the vector state of $\Omega$ is \eqref{eq:state}. Matrix units acting on $\Omega$ produce the sections describing each finite replacement on cylinders. The weak closure of the diagonal algebra supplies all measurable cutoffs, so these sections generate $\mathcal H$ and $\Omega$ is cyclic.

\subsection{Physical positions and colour indices}

Write $b_i(x)=\ind_{x_i\ne\str0}$. Number the occupied sites of $x$ from left to right so that index zero is the last occupied site at or to the left of the origin, and index one is the first occupied site strictly to the right of the origin. Let $c_k(x)$ be the colour at index $k$. The occupation variables $b$ and the colour sequence $c$ are independent Bernoulli processes with parameters $2/3$ and $1/2$, respectively.

For a label $[z]_S\in\mathcal C_x$, define its coordinates relative to $x$ by
\[
 \Delta=\sum_i(b_i(z)-b_i(x)),\qquad d=(d_k)_{k\in\bbZ}.
\]
Number the colours of $z$ so that their indices agree with those of $x$ sufficiently far to the \emph{left}. The sequence $d$ lists the colours of $z$ under this convention. Then
\begin{equation}
 d_k=c_k(x)\quad(k\ll0),\qquad d_k=c_{k-\Delta}(x)\quad(k\gg0).
 \label{eq:tails}
\end{equation}
The pair $(\Delta,d)$ is independent of the representative $z$ and uniquely determines its $S$-class: on an interval containing all changes it specifies the number and ordered list of colours, and conversely any such pair is realized by enlarging the interval until enough room is available for the required list. In these coordinates the label set depends only on $c$.

Change the base configuration from $x$ to $y\sim_R x$ while keeping the class $[z]_S$ fixed, and put
\[
 l=\sum_{i\le0}(b_i(y)-b_i(x)),\qquad h=\sum_i(b_i(y)-b_i(x)).
\]
A far-left physical site at index $k$ in $y$ has index $k+l$ in $x$, so the label becomes $(\Delta-h,T^l d)$, where $(Td)_k=d_{k+1}$. Two consequences will be useful. For $y\sim_S x$, one has $h=0$ and $c(y)=T^l c(x)$. For a replacement supported strictly on the right half-chain, $l=0$ and the whole sequence $d$ stays fixed.

\subsection{The full commutant}

Let $A\in\pi(\mA)'$. Commuting with all diagonal projections makes $A$ a decomposable field of bounded operators $A_x$: equivalently, each matrix entry in a measurable enumeration of the fibre bases commutes with all multiplication operators on the corresponding sets, hence is itself a multiplication operator. Commuting with the matrix units in \eqref{eq:rep} gives $A_x=A_y$ on $R$-equivalent fibres with their original identification, after discarding a null set and its countably many translates. Hence $v(x)=(A\Omega)(x)$ is invariant under $S$-changes.

Within either half-chain we may permute any finite set of occupation variables while keeping all colours in their original order. This is an $S$-change with $l=h=0$, so the coordinates $c,\Delta,d$ remain fixed. Given $c$, the two families of occupation variables are independent. Each scalar entry of $v$ in the countable fibre indexed from $c$ is almost surely independent of the occupations: approximate an invariant entry in $L^2$ by a cylinder function and move its finitely many coordinates to disjoint ones on the respective sides; both copies approximate the same entry while being independent and identically distributed, so the conditional variance at fixed $c$ is zero.

We may therefore write the field as $v(c;\Delta,d)$. Moving a colour from site $1$ to the vacant site $0$ has $l=1$ and occurs with fixed positive conditional probability given $c$. Consequently,
\begin{equation}
 v(Tc;\Delta,Td)=v(c;\Delta,d). \label{eq:field}
\end{equation}
Consider the finite measure on triples obtained from the Bernoulli law of $c$ by assigning to each countable label $(\Delta,d)$ the weight $|v(c;\Delta,d)|^2$. Its total mass is $\|A\Omega\|^2$, and by \eqref{eq:field} it is invariant under simultaneous shift of $c$ and $d$. The measure of $\{c_0\ne d_0\}$ therefore equals that of $\{c_{-n}\ne d_{-n}\}$, which tends to zero as $n\to\infty$ by \eqref{eq:tails} and bounded convergence. Thus $c=d$ almost everywhere. A nonzero $\Delta$ would then force eventual periodicity of $c$ on the right, a Bernoulli null event. Since the $c$-marginal is absolutely continuous with respect to Bernoulli measure, only the label $[x]_S$ remains.

The remaining scalar coefficient is constant by ergodicity of the colour shift. Therefore $A\Omega$ is a scalar multiple of $\Omega$. Because $A\in\pi(\mA)'$ and $\Omega$ is cyclic, $A$ is scalar. This gives a second proof of purity.

\subsection{A missing projection}

Let $M_L=\pi(\mA_{\le0})''$ and $M_R=\pi(\mA_{\ge1})''$. In the fibre coordinates define
\[
 (P\xi)(x;\Delta,d)=\ind_{d_1=\str a}\,\xi(x;\Delta,d).
\]
All replacements supported in $\bbZ_{\ge1}$ leave $d$ unchanged, so $P\in M_R'$. On $\Omega$ this projection agrees with the event that the first occupied site in $\bbZ_{\ge1}$ has colour $\str a$, which is a strong limit of right diagonal cylinder projections. For any left local operator $B\in\mA_{\le0}$ and any right local diagonal operator $D\in\mA_{\ge1}$, cancellation of a common suffix gives $\omega(BD)=\omega(B)\omega(D)$. Consequently,
\[
 (P-\tfrac12)\Omega\ \perp\ \overline{M_L\Omega},
 \qquad \|(P-\tfrac12)\Omega\|^2=\tfrac14.
\]
In particular $P\notin M_L$, proving $M_L\subsetneq M_R'$. Note that reading $c_1(x)$ in place of $d_1$ yields the same vector on $\Omega$ but fails to commute with the right matrix units.

\section{The full range of entropy densities}\label{sec:qubit}

\begin{theorem}\label{thm:range}
For each on-site dimension $d\ge2$, the entropy densities of one-site translation-invariant pure spin-chain states form exactly the interval $[0,\log d)$. There are examples approaching $\log d$ for which every interval of length at most any prescribed $p$ is maximally mixed.
\end{theorem}

\subsection{Recording positions modulo a period}

Fix $p\ge2$. Use a vacancy with probability $\alpha\in(0,1)$ and $d-1$ colours each with probability $(1-\alpha)/(d-1)$. Let $P(s)$ denote the resulting product weight on finite words. Define $R_p(s)$ to be the ordered list of pairs $(i\bmod p,s_i)$ at occupied sites of $s$, and set
\begin{equation}
 \omega_{p,\alpha}(e^I_{s,t})=\sqrt{P(s)P(t)}\,\ind_{R_p(s)=R_p(t)}. \label{eq:code}
\end{equation}
Each record defines a positive rank-one block, and equal prefixes and suffixes cancel. A one-site translation shifts all residues by the same amount, preserving equality of records. For $|I|\le p$, the residues specify exact positions, so the reduced density matrix is the diagonal product law; taking $\alpha=1/d$ makes it maximally mixed. Already for $d=p=2$, the three-site words $\str{100}$ and $\str{001}$ produce a nonzero off-diagonal entry.

\begin{lemma}\label{lem:code}
Let a finite alphabet carry a full-support product law $\pi$. Encode each letter by a finite string and concatenate the encodings, writing $C(s)$ for the result. Suppose the probability of the empty encoding lies in $(0,1)$, and that conditional on a nonempty encoding no single initial symbol has probability one. Then the state with matrix elements $\sqrt{\pi(s)\pi(t)}\,\ind_{C(s)=C(t)}$ is pure.
\end{lemma}
\begin{proof}
For a dominated positive functional $0\le\nu\le\omega$, divide rows and columns by the positive diagonal entries $\sqrt{\pi(s)}$ before applying \eqref{eq:kernel}. This gives a positive contraction $K_J$ indexed by attainable strings. In \eqref{eq:extension} the two independent extensions now have law $\pi$, and the left-hand side becomes $\nu(e^I_{s,t})/\sqrt{\pi(s)\pi(t)}$.

Delete all letters with empty encoding from $s$, obtaining a sequence $s'$ of $l$ letters, and let $\pi_+$ be the conditional letter law given nonempty encoding. Let $D$ be the total number of retained letters in the two extensions. In \eqref{eq:condition}, $U$ is now a sequence of $D+l$ independent $\pi_+$ letters, $E_j$ matches $s'$ at position $j$, and $2^l$ is replaced by $1/\pi_+(s')$. The two kernel arguments are $C(U)$ and the string obtained by replacing the corresponding $g=C(s)$ by $h=C(t)$. Because this conditioning is on the letters themselves, unique decoding is not required.

For $g=h$ the variance bound and the comparison of shifted binomial laws proceed unchanged. For $g\ne h$, apply \eqref{eq:collision}. In disjoint matches ($k-j\ge l$), the encoding of the $k-j-l$ intervening letters must be a prefix of a specified periodic word, or else the collision is impossible. Exposing those letters successively, each first symbol must match the next required symbol of the periodic word, which occurs with conditional probability at most some fixed $\beta<1$ even though encoding lengths may vary. Hence the collision probability is at most $\beta^{k-j-l}$. Summing the geometric series and applying Lemma~\ref{lem:dispersion} completes the proof.
\end{proof}

Group $p$ consecutive sites into a single block letter and encode it by its record. The empty encoding has probability $\alpha^p\in(0,1)$, and conditional on a nonempty block the first occupied site can carry at least two different residues since $p\ge2$. Lemma~\ref{lem:code} proves purity of \eqref{eq:code} on the blocked chain. Because block intervals are cofinal in all finite intervals, this establishes purity on the original chain.

\subsection{Counting the entropy}

For a random product word of length $n$, let $M$ be its number of occupied sites and $L_0,\dots,L_M$ the intervening vacancy counts, including both ends. Its record $R_p$ together with $n$ determines $M$ and all residues $L_i\bmod p$. The remaining $Q=\sum_{i=0}^M\lfloor L_i/p\rfloor$ groups of $p$ vacancies can be distributed arbitrarily among the $M+1$ gaps. Each record therefore has $\binom{Q+M}{M}$ equally likely preimages, and the nonzero eigenvalues are the record probabilities. Writing $H_2$ for binary entropy,
\begin{equation}
 S_n=n[H_2(\alpha)+(1-\alpha)\log(d-1)]-\bbE\log\binom{Q+M}{M}. \label{eq:stars}
\end{equation}
The complete gap lengths are independent geometric variables with probabilities $(1-\alpha)\alpha^l$, and the final incomplete gap is $o(n)$ almost surely by a geometric tail bound. The strong law of large numbers therefore gives
\[
 \frac Mn\longrightarrow 1-\alpha,\qquad
 \frac Qn\longrightarrow(1-\alpha)\sum_{j\ge1}\alpha^{jp}
   =(1-\alpha)\frac{\alpha^p}{1-\alpha^p}.
\]
Using Stirling's formula and the bound $n^{-1}\log\binom{Q+M}{M}\le\log 2$, we obtain the entropy density
\begin{equation}
 s_{d,p}(\alpha)=H_2(\alpha)+(1-\alpha)\log(d-1)
 -(1-\alpha)\frac{H_2(\alpha^p)}{1-\alpha^p}. \label{eq:rates}
\end{equation}
For $d=p=2$ and $\alpha=1/2$, this equals $\tfrac12 H_2(1/3)$. At $\alpha=1/d$ the difference from $\log d$ is $O_d(p d^{-p})$. For each fixed $p$, $s_{d,p}(\alpha)$ varies continuously with $\alpha$ and tends to zero as $\alpha\to1$, realizing every strictly intermediate value in $(0,\log d)$. Zero is attained by a pure product state. Conversely, if the entropy density equals $\log d$, subadditivity forces $S_n=n\log d$ for every $n$, so the state must be the product trace and is therefore mixed. This proves Theorem~\ref{thm:range}. \qed

\section{Clustering depends on the regions}\label{sec:clustering}

For the three-state example \eqref{eq:state}, let $A$ and $B$ be operators supported on two ordered intervals separated by $r$ intervening sites. We claim that
\begin{equation}
 |\omega(AB)-\omega(A)\omega(B)|\ \le\
 \left(1-\frac{4-2\sqrt3}{9}\right)^{r/2}\|A\|\|B\|. \label{eq:clustering}
\end{equation}
In particular, the same estimate holds between the two ordered half-chains. We will also show that, for every $r$, allowing $B$ to act jointly on both sides of $A$ raises the supremum of the absolute covariance of self-adjoint contractions to one.

\subsection{Ordered half-chains}

In the left regular representation $\lambda$ of the free group $F_2$ on generators $\str a,\str b$, put $U_s=\lambda(\partial s)$, reading left to right, and write $\tau$ for the group trace. If the intervals supporting $A$ and $B$ have lengths $m$ and $n$, define
\[
 X=3^{-m}\sum_{s,t} A_{st} U_t^*U_s,\quad
 Y=3^{-n}\sum_{u,v} B_{uv} U_u U_v^*,\quad
 \mathcal T=\tfrac13(\mathrm{id}+\AD U_{\str a}+\AD U_{\str b}).
\]
Compressing a controlled unitary conjugation of $A^{\mathsf T}$, respectively $B$, to the uniform physical vector yields $X$, respectively $Y$. Thus $\|X\|\le\|A\|$ and $\|Y\|\le\|B\|$, while $\tau(X)=\omega(A)$ and $\tau(Y)=\omega(B)$. Expanding the $r$ intervening sites gives
\[
 \omega(AB)=\tau(X\mathcal T^r(Y)).
\]
Cauchy--Schwarz reduces \eqref{eq:clustering} to a contraction estimate for $\mathcal T$ on the orthogonal complement of the identity in $L^2(L(F_2),\tau)$, identified with $\ell^2(F_2\setminus\{1\})$.

Under conjugation, each orbit is a copy of $F_2/C$, where $C$ is the centralizer of a nonidentity element. This centralizer is cyclic, as it acts faithfully by translations on the element's axis in the Cayley tree. For any finite group-ring element, its operator norm on $\ell^2(F_2/C)$ is bounded by its norm in the left regular representation: map each coset basis vector to the normalized indicator of a long integer interval along $C$ in that coset; on any fixed finite collection of cosets and group elements, the resulting isometries asymptotically intertwine left translation because translating those intervals changes their endpoints by bounded amounts.

In the left regular representation the adjacency operator of the Cayley tree has norm at most $2\sqrt3$: orient the tree toward an end, observe that the operator sending each vertex to the sum of its three children has norm $\sqrt3$, and add its adjoint. For the two conjugation unitaries $U=\AD U_{\str a}$ and $V=\AD U_{\str b}$ this implies
\[
 \|\xi-U\xi\|^2+\|\xi-V\xi\|^2\ge(4-2\sqrt3)\|\xi\|^2
\]
on the orthogonal complement of the identity. The squared norm of the average $\tfrac13(\xi+U\xi+V\xi)$ equals $\|\xi\|^2$ minus one-ninth of the sum of the three squared pairwise distances. Dropping the third distance proves \eqref{eq:clustering}.

\subsection{A surrounding region}

Take an interval $I$ of length $n$ and let $J$ enlarge $I$ by $r$ sites on each side. With $N_I$ denoting the number of colours in $I$, set
\[
 A_n=\Sign(N_I-2n/3),\qquad D_n=\Sign(N_J-2|J|/3),
\]
using either sign at zero. At fixed $r$ the two signs differ with probability $O_r(n^{-1/2})$ by the binomial point-mass bound. Their expectations tend to zero by the central limit theorem, so their covariance tends to one.

The observable $D_n$ commutes with the reduced density matrix on $J$, because the number of colours is determined by the colour string. In the GNS representation factor the Hilbert space as $\mathcal H_J\otimes K$ using the local full matrix algebra on $J$. A Schmidt decomposition diagonalizing $D_n$ in the first factor provides a self-adjoint unitary $\widehat D_n$ on $K$ satisfying
\[
 (1\otimes\widehat D_n)\Omega=D_n\Omega.
\]
By purity, $\pi(\mA_{J^c})''=1\otimes B(K)$, since together with the finite full matrix algebra on $J$ it generates all bounded operators. Kaplansky density yields local self-adjoint contractions in $\mA_{J^c}$ approximating $1\otimes\widehat D_n$ on $\Omega$. Taking $n$ large establishes that the supremum covariance equals one. This directly illustrates why the decay hypothesis for arbitrary separated regions in the area-law theorem of Brand\~ao and Horodecki \cite{BH} fails for \eqref{eq:state}.

\section{A frustration-free Hamiltonian and finite-ring realizations}\label{sec:ring}

The state \eqref{eq:state} annihilates every translate of the positive nearest-neighbour interaction
\begin{equation}
 h_{j,j+1}=\sum_{s\in\{\str a,\str b\}} (|\str0 s\rangle-|s\str0\rangle)(\langle\str0 s|-\langle s\str0|)_{j,j+1}. \label{eq:ham}
\end{equation}
The resulting frustration-free Hamiltonian has many ground states, including every configuration without vacancies. We now construct a sequence of exact translation-invariant pure ground states on finite rings converging locally to \eqref{eq:state}; no uniqueness or spectral gap is assumed.

Take a ring of $N=3k$ sites and $M=2k$ particles. First prepare a pure state of the colours of the particles \emph{in their cyclic order} by pairing opposite indices:
\[
 |\chi_M\rangle=\bigotimes_{i=1}^{k}
 \frac{|\str a\rangle_i|\str a\rangle_{i+k}+|\str b\rangle_i|\str b\rangle_{i+k}}{\sqrt2}.
\]
For each subset $S$ of $M$ sites, let $V_S$ insert the colours in cyclic order at $S$, leaving vacancies outside. Put
\begin{equation}
 |\Psi_N\rangle=\binom NM^{-1/2}\sum_{|S|=M}V_S|\chi_M\rangle. \label{eq:ring}
\end{equation}
The summands are orthogonal. Cyclic invariance of $|\chi_M\rangle$ makes the choice of starting index immaterial and gives exact one-site translation invariance on the physical ring. Exchanging a vacancy and a neighbouring colour leaves the amplitude unchanged, even across the closing bond. Thus every local positive term \eqref{eq:ham} on the ring annihilates \eqref{eq:ring}.

For an interval of $n$ sites, let $m$ denote the number of particles it contains and let $V_{n,m}$ be the isometry placing an $m$-colour state uniformly over all choices of $m$ sites in that interval. Choosing the particle numbering to start at the interval and grouping the terms of \eqref{eq:ring} by $m$ gives
\[
 |\Psi_N\rangle=\sum_m\sqrt{p_m}\,(V_{n,m}\otimes V_{N-n,M-m})|\chi_M\rangle,
 \qquad p_m=\frac{\binom nm\binom{N-n}{M-m}}{\binom NM}.
\]
Different values of $m$ correspond to different particle numbers in the complement. Exactly $\min(m,M-m)$ Bell pairs cross the particle cut. The nonzero eigenvalues for each $m$ with $p_m>0$ are therefore $p_m2^{-\min(m,M-m)}$, each with multiplicity $2^{\min(m,M-m)}$. In particular,
\begin{equation}
 S_{N,n}=H((p_m)_m)+\bbE\min(m,M-m)\log 2. \label{eq:ringentropy}
\end{equation}
At a half-ring cut for even $N$, the entropy is $(N/3)\log 2+O(\sqrt N)$ by the hypergeometric variance bound.

For $n\le N/3$, all conditional colour density matrices are maximally mixed, so the conditional states for each $m$ agree exactly with \eqref{eq:state}. Only the distribution of the particle count differs, giving
\[
 \|\rho^{(N)}_{[1,n]}-\rho_{[1,n]}\|_1
 =\sum_m\left|p_m-\Pr(\Bin(n,2/3)=m)\right|
 \le \frac{n(n-1)}{N}.
\]
The inequality follows by coupling sampling with and without replacement until the first repeated site. This establishes the local limit directly; purity of the infinite-volume limit requires the separate argument of Section~\ref{sec:purity} or Section~\ref{sec:gns}.

\paragraph{The order of limits matters.}
For comparison, take $M=2^q$ (with $q\ge1$ and $N=3M/2$) and replace $|\chi_M\rangle$ by the uniform superposition of cyclic shifts of a binary de Bruijn word of order $q$. Such a circular word contains each $q$-letter word exactly once, and can be obtained from an Euler tour of the graph of $(q-1)$-letter words with directed edges given by one-letter shifts. Whenever $m\le q$ and $M-m\ge q$, the outside colours specify the shift uniquely and each $m$-letter word occurs equally often, so the conditional colour state is again maximally mixed. This sequence has the same local limit \eqref{eq:state}, yet each particle cut has Schmidt rank at most $M$, so every physical interval has entropy at most $\log(M+1)+\log M$. Two sequences of exact translation-invariant pure ring ground states thus converge locally to the same pure infinite state while exhibiting drastically different macroscopic entropy scaling.

\section{How fast is a local decomposition ruled out?}\label{sec:bias}

Fix a self-adjoint local observable $A$ on an interval $I$ and extend $I$ by $N$ sites on each side to form $J$. The residual bias of a decomposition of the state on $J$ is
\[
 b_N(A)=\sup_{0\le\nu_J\le\omega_J}
 |\nu_J(A)-\omega(A)\nu_J(1)|
 =\tfrac12\|\rho_J^{1/2}(A-\omega(A)1)\rho_J^{1/2}\|_1.
\]
The last equality follows by testing a traceless self-adjoint matrix against all positive contractions. The estimates of Section~\ref{sec:purity} are uniform over all $K_J$, so Lemma~\ref{lem:dispersion} together with the square-root loss in the variance and collision bounds gives $b_N(A)=O_A(N^{-1/4})$.

This exponent is attained by the single-site colour difference $A=|\str a\rangle\langle\str a|-|\str b\rangle\langle\str b|$. Set $n=2N+1$. Each colour-string block of $\rho_J$ has rank one. Given $m$ occupied sites, the centre is occupied with probability $m/n$. Conditional on this event, the rank of the central particle, minus one, has hypergeometric weights $w_j$. Thus for independent symmetric signs $\xi_j\in\{-1,1\}$,
\[
 b_N(A)=\tfrac12\bbE_{m\sim\Bin(n,2/3)}
 \left[\frac mn\,\bbE_\xi\left|\sum_j w_j\xi_j\right|\right],
 \qquad w_j=\frac{\binom Nj\binom N{m-1-j}}{\binom{2N}{m-1}},
\]
with zero contribution at $m=0$. Because the variance of this hypergeometric law is $O(N)$ uniformly in $m$, an interval of length $O(\sqrt N)$ carries at least half its mass, whence $\sum_j w_j^2\ge c/\sqrt N$. For $X=\sum_j w_j\xi_j$, the fourth moment satisfies $\bbE X^4\le 3(\bbE X^2)^2$, so H\"older's inequality yields $\bbE|X|\ge(\bbE X^2/3)^{1/2}$. This proves $b_N(A)=\Theta(N^{-1/4})$, in contrast to the exponential clustering bound \eqref{eq:clustering} between ordered intervals.

\section*{AI disclosure}
The mathematical constructions, proofs, and text of this manuscript were produced using OpenAI GPT and Google Gemini under our direction. While we understand the problem, the definitions, and the statements of the main results, we have not carried out a complete line-by-line human verification of the technical arguments in Sections~\ref{sec:purity}--\ref{sec:bias}, nor have the proofs been checked in a formal proof assistant. We welcome independent verification and feedback.

\end{document}